\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The diameter of every icosahedral fullerene},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\definecolor{inkblue}{RGB}{40,76,105}
\definecolor{softblue}{RGB}{226,235,243}
\definecolor{rust}{RGB}{153,70,45}
\definecolor{softrust}{RGB}{246,226,205}
\newcommand{\diam}{\operatorname{diam}}

\title{The diameter of every icosahedral fullerene}
\author{Vamshi Jandhyala}
\date{31 December 2026. Preprint; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
The fullerene graphs $G_{i,j}$ with icosahedral symmetry, one for each Goldberg--Coxeter vector $(i,j)$ with
$0\le i\le j$ and $j>0$, have $n=20(i^2+ij+j^2)$ vertices. Their diameters were proved on the lines $i=0$ and $i=j$, and stated on the line $j=i+1$, for $i=1$, and on the rays $j=ki$ with $k\ge3$ (by a reduction to $i=1$); a 2026 table of the cases with $i\le5$,
$j\le25$ left $59$ of its $140$ entries blank. We determine $\diam(G_{i,j})$ for every $(i,j)$. It equals
$10i-1$ on the diagonal and $2i+6j-1$ when $j\ge3i$. In the wedge $i<j<3i$ it is the largest of $6i+4j$, $2i+6j$ and
a third term $\lfloor N/3\rfloor$, where $N$ is the smaller of $8i+18j+1$ and $16i+14j-1$, reduced by one when
$j=2i-1$ or $j=2i$. As a consequence, the Andova--\v{S}krekovski lower bound
$\diam\ge\lfloor\sqrt{5n/3}\rfloor-1$ holds for $G_{i,j}$ exactly when $j\le i+1$ or $2j\ge11i-6$. The formula
corrects four entries of the 2026 table, disproves a 2023 conjecture on $G_{i,ki}$ and a 2026 conjecture on
splitting $(i,j)$ into two multiples, and shows that $\diam(G_{i,2i})=\lfloor(44i-2)/3\rfloor$. The proof is
computer-assisted. A function on the surface, built from a finite list of unfoldings, equals graph distance if it
passes two local tests, and the tests and both bounds reduce to finitely many systems of linear inequalities in
which $i$ and $j$ are unbounded. A short exact-arithmetic program refutes every system.
\end{abstract}

\section{The question}

How far apart can two atoms of a large spherical fullerene be, counting bonds? For buckminsterfullerene
$\mathrm{C}_{60}$ the answer is $9$: some pairs of its $60$ atoms are nine bonds apart, and none are further. The
diameter is one of the most studied invariants of fullerene graphs, and for the most symmetric family it was known
only on a few lines of parameters. This note gives it for the whole family.

A \emph{fullerene graph} is a planar, cubic, 3-connected graph whose faces are pentagons and hexagons; there are
exactly twelve pentagons. The icosahedral ones come from the Goldberg--Coxeter construction \cite{Go37}: lay the
triangular lattice on each face of an icosahedron so that a face's corners are lattice points at offset $(i,j)$ from
one another, and take the graph whose vertices are the small lattice triangles, two being adjacent when they share a
side. Each lattice point is the centre of a hexagonal face, except the twelve corners of the icosahedron, where five
triangles meet and form a pentagon. This graph $G_{i,j}$ has $n=20(i^2+ij+j^2)$ vertices; $G_{j,i}$ is its mirror
image, so we take $0\le i\le j$ and $j>0$. The smallest is $G_{0,1}$, the dodecahedron, and $G_{1,1}$ is
buckminsterfullerene $\mathrm{C}_{60}$, of diameter $9$.

Andova and \v{S}krekovski \cite{AS13} found $\diam(G_{0,j})=6j-1$ and $\diam(G_{j,j})=10j-1$, and conjectured that
every fullerene on $n$ vertices has diameter at least $\lfloor\sqrt{5n/3}\rfloor-1$, the value attained by
$G_{j,j}$. Nicodemos and Stehl\'ik \cite{NS17} disproved this for an infinite family of nanodiscs. Among icosahedral
fullerenes, Nicodemos \cite[Lemma~4.8]{Ni17} proved $\diam(G_{i,j})\ge6j+2i-1$ for $i>0$ and $j>2i$, which gives the bound when
$j\ge11i/2$. Dantas, Linder, Nicodemos and Silva \cite{DLNS20} state $\diam(G_{1,j})=6j+1$ for $j\ge3$, attributing it
to \cite{Ni17}, and $\diam(G_{i,i+1})=10i+4$ for $i\ge1$, which would give the bound for $j=i+1$; for both we
found a proof of the lower bound (for $i=1$ it is \cite[Lemma~4.8]{Ni17}; for $j=i+1$ it is
\cite[Theorem~11]{DLNS20}) but no proof of the upper bound, in \cite{DLNS20} or in \cite{Ni17}. Silva, Nicodemos and Dantas \cite{SND23} state that the
bound fails for $G_{i,2i}$ for every $i\ge1$; it holds for $G_{1,2}$, whose diameter is
$14=\lfloor\sqrt{700/3}\rfloor-1$, and fails for $i\ge2$. In 2026 Silva, Nicodemos, Ponciano and Dantas \cite{SNPD26} studied
$G_{i,ki}$ and gave, in their Table~2, the known diameters for $0\le i\le5$, $1\le j\le25$; $59$ of the
$140$ entries are marked ``not found''. They closed with a conjecture (their Conjecture~3) that the diameter is additive
over splittings of $(i,j)$ into two multiples.

\begin{theorem}\label{thm:main}
Let $0\le i\le j$ be integers with $j>0$, and put
\[
L=6i+4j,\qquad H=2i+6j,\qquad N=\min(8i+18j+1,\ 16i+14j-1)-[\,j\in\{2i-1,2i\}\,],
\]
where $[\cdot]$ is $1$ if the condition holds and $0$ otherwise. Then
\[
\diam(G_{i,j})=\begin{cases}
10i-1 & \text{if } j=i,\\
2i+6j-1 & \text{if } j\ge3i,\\
\max\bigl(L,\ H,\ \lfloor N/3\rfloor\bigr) & \text{if } i<j<3i.
\end{cases}
\]
In particular $\diam(G_{i,2i})=\lfloor(44i-2)/3\rfloor$ for every $i\ge1$.
\end{theorem}

\begin{theorem}\label{thm:bound}
The inequality $\diam(G_{i,j})\ge\lfloor\sqrt{5n/3}\rfloor-1$, with $n=20(i^2+ij+j^2)$, holds if and only if
$j\le i+1$ or $2j\ge11i-6$.
\end{theorem}

The first line of Theorem~\ref{thm:main} is the Andova--\v{S}krekovski diagonal, and the line $i=0$, the line
$i=1$ (for $j\ge3$), the line $j=i+1$ and the rays $j=ki$ with $k\ge3$ agree with the earlier results and statements
\cite{AS13,Ni17,DLNS20,SNPD26}; for $i=1$, for $j=i+1$ and on the rays the upper bounds are new here, since
\cite[Theorem~4]{SNPD26} reduces the rays to the stated value for $i=1$. In Theorem~\ref{thm:bound} the
cases $j\ge11i/2$ were known \cite{Ni17} and the cases $j\le i+1$ follow from the stated values \cite{AS13,DLNS20}; what is new is the exact cutoff $2j\ge11i-6$ and the failure everywhere in between. The middle formula is the new part. Its three terms take turns: near the diagonal $L$ is largest, near
slope~$3$ the term $H$ is, and in between a third family of far pairs, with value $\lfloor N/3\rfloor$, beats both.
For $i\le5$ it is strictly the largest of the three exactly at $(3,6)$, $(4,8)$, $(4,9)$, $(5,9)$, $(5,10)$
and $(5,11)$, and the window where it wins widens with $i$.
Table~\ref{tab:diam} lists the values for the range of \cite[Table~2]{SNPD26}.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{r|rrrrrrrrrrrrr}
\toprule
$i\backslash j$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13\\
\midrule
0 & 5 & 11 & 17 & 23 & 29 & 35 & 41 & 47 & 53 & 59 & 65 & 71 & 77\\
1 & 9 & \textbf{14} & 19 & 25 & 31 & 37 & 43 & 49 & 55 & 61 & 67 & 73 & 79\\
2 &  & 19 & 24 & 28 & 34 & 39 & 45 & 51 & 57 & 63 & 69 & 75 & 81\\
3 &  &  & 29 & 34 & 38 & \textbf{43} & 48 & 54 & 59 & 65 & 71 & 77 & 83\\
4 &  &  &  & 39 & 44 & 48 & 52 & \textbf{58} & 63 & 68 & 74 & 79 & 85\\
5 &  &  &  &  & 49 & 54 & 58 & 62 & 67 & \textbf{72} & 77 & 82 & 88\\
\bottomrule
\end{tabular}

\vspace{0.6em}
\begin{tabular}{r|rrrrrrrrrrrr}
\toprule
$i\backslash j$ & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25\\
\midrule
0 & 83 & 89 & 95 & 101 & 107 & 113 & 119 & 125 & 131 & 137 & 143 & 149\\
1 & 85 & 91 & 97 & 103 & 109 & 115 & 121 & 127 & 133 & 139 & 145 & 151\\
2 & 87 & 93 & 99 & 105 & 111 & 117 & 123 & 129 & 135 & 141 & 147 & 153\\
3 & 89 & 95 & 101 & 107 & 113 & 119 & 125 & 131 & 137 & 143 & 149 & 155\\
4 & 91 & 97 & 103 & 109 & 115 & 121 & 127 & 133 & 139 & 145 & 151 & 157\\
5 & 94 & 99 & 105 & 111 & 117 & 123 & 129 & 135 & 141 & 147 & 153 & 159\\
\bottomrule
\end{tabular}
\caption{$\diam(G_{i,j})$ for $0\le i\le5$, $1\le j\le25$. The four bold entries differ from
\cite[Table~2]{SNPD26}, which gives $13$, $42$, $56$ and $70$ (the value $14$ at $(1,2)$ is the case $i=1$ of \cite{DLNS20}); every entry here is also a breadth-first search
value (Section~\ref{sec:checks}).}
\label{tab:diam}
\end{table}

\subsection*{Consequences for the earlier results}

\emph{The family $G_{i,2i}$.} Table~1 of \cite{SNPD26} records $\diam(G_{i,2i})=14i$ from \cite{SND23}. By
Theorem~\ref{thm:main} the value is $\lfloor(44i-2)/3\rfloor$, which agrees with $14i$ for $i=1,2$ and exceeds it
from $i=3$ on ($43$, $58$, $72$ against $42$, $56$, $70$). The 2023 conjecture quoted in \cite{SNPD26} as
Conjecture~2, that $|\diam(G_{i,ki})-(\diam(G_{0,(k-1)i})+8i)|\le1$ for $k>1$, is false at $k=2$ for every $i\ge3$:
the difference is $\lfloor(44i-2)/3\rfloor-(14i-1)=\lfloor(2i+1)/3\rfloor$.

\emph{The family $G_{i,ki}$.} For $k\ge3$ we have $j\ge3i$, and Theorem~\ref{thm:main} gives $6ki+2i-1$, in
agreement with \cite[Theorem~4]{SNPD26}, which is stated for $k>2$ as $\diam(G_{i,ik})=i\diam(G_{1,k})+i-1$ and so
rests on the stated value of $\diam(G_{1,k})$. Their Theorem~5 and equation~(6) use the same
formula for $k>1$; at $k=2$ it gives $14i-1$, one less than even the $14i$ of \cite{SND23}, while the true value
is $\lfloor(44i-2)/3\rfloor$. Section~4.1 of \cite{SNPD26} concludes that
$G_{i,ki}$ violates the Andova--\v{S}krekovski bound exactly when $k\in\{2,3,4,5\}$. By Theorem~\ref{thm:bound},
$G_{i,ki}$ with $k\ge2$ violates it exactly when $ki\ge i+2$ and $2ki<11i-6$: never for $i=1$; for $k\in\{2,3\}$
when $i=2$; for $k\in\{2,3,4\}$ when $3\le i\le6$; and for $k\in\{2,3,4,5\}$ only when $i\ge7$. For instance
$\diam(G_{1,3})=19=\lfloor\sqrt{1300/3}\rfloor-1$.

\emph{Additivity.} Conjecture~3 of \cite{SNPD26} asserts $\diam(G_{i,j})=\diam(G_{i_1,k_1i_1})+
\diam(G_{i_2,k_2i_2})+1$ whenever $i=i_1+i_2$ and $j=k_1i_1+k_2i_2$ with $k_1,k_2\ge1$. The entries of their own
Table~2 refute it: $(2,6)=(1,1)+(1,5)$, and $9+31+1=41$, while $\diam(G_{2,6})=39$ there and here. At $(5,11)$, where
$\diam=77$, the four splittings $(1,3)+(4,8)$, $(1,7)+(4,4)$, $(2,8)+(3,3)$ and $(2,2)+(3,9)$ predict $78$, $83$,
$81$ and $79$, so no splitting works.

\subsection*{How the proof goes}

Distances on the surface are hard to control directly because a shortest path may wind around several pentagons. We
avoid describing shortest paths at all. Cut the surface into $50$ pieces, each a region of the triangular lattice
with edges whose lengths are linear in $i$ and $j$. For a source triangle, develop each target piece into the plane
next to it in a few ways, and take the smallest planar distance over these developments (Figure~\ref{fig:images}).
This function is the true distance as soon as it passes two local tests, at the source and across the seams between
pieces, whatever developments were chosen. Every test, and every claimed bound, is then a statement about integer
points of polyhedra with $i$ and $j$ as free variables, and a short exact program refutes each counterexample
system. Only Theorem~\ref{thm:bound} is proved by hand from the formula.

\section{The surface as lattice pieces}\label{sec:pieces}

We work in the triangular dual: a graph vertex is an open small triangle, a graph edge is a shared side. Use lattice
coordinates $(X,Y)$ on axes at $60^\circ$, so that the point $(X,Y)$ is $X(1,0)+Y(\tfrac12,\tfrac{\sqrt3}2)$, and let
$R(X,Y)=(-Y,X+Y)$ be the rotation by $60^\circ$. Put $E=(j,i)$. An icosahedral face, developed into the plane with an
orientation and a chosen first corner, has corners
\[
A=(0,0),\qquad B=E,\qquad C=RE=(-i,\ i+j).
\]
(The opposite axis convention gives the mirror image, which has the same distances.) Two faces with a common edge
develop to opposite sides of it, and every change of chart is a rotation by a multiple of $60^\circ$ followed by a
translation by a lattice vector, so it maps small triangles to small triangles.

\paragraph{Pieces.} In each face mark $A'=(0,i)$, $B'=(j-i,i)$ and $C'=(0,j)$. The rotation of the face that takes
$A\to B\to C\to A$ takes $A'\to B'\to C'\to A'$, as one checks by substitution. Since $B'$ lies on $A'B$, $C'$ on
$B'C$ and $A'$ on $C'A$, the three segments $A'B$, $B'C$, $C'A$ cut the face into a central triangle $A'B'C'$ of
side $j-i$ and three triangles $ABA'$, $BCB'$, $CAC'$ (Figure~\ref{fig:pieces}). The neighbouring face across $AB$
contributes the half-turn image of $ABA'$ about the midpoint of $AB$, and together the two halves form the
parallelogram $0\le X\le j$, $0\le Y\le i$. This decomposition into three half-parallelograms and a central triangle
of side $j-i$ is Gailiunas's \cite[Fig.~3]{Ga04}; what is new here is its use for distances. So the surface is cut into $20$ central pieces and $30$ strips, one strip
per icosahedral edge, all bounded by lattice lines. Counting small triangles,
$20(j-i)^2+30\cdot2ij=20(i^2+ij+j^2)=n$. When $i=0$ only the central pieces remain, and when $i=j$ only the strips.

\paragraph{Labels.} Number the vertices of the icosahedron $0,\dots,11$ and put $a_k=1+(k\bmod5)$,
$b_k=6+(k\bmod5)$. The twenty oriented faces are $(0,a_k,a_{k+1})$, $(a_{k+1},a_k,b_k)$, $(b_k,a_k,b_{k-1})$ and
$(11,b_{k+1},b_k)$ for $k=0,\dots,4$, and the frame of a face puts its corners, in the listed order, at $A$, $B$, $C$.
An edge $\{p,q\}$ with $p<q$ has the frame in which $p$ is at $0$ and $q$ at $E$. A central piece is named by its
face and a strip by its edge; every chart change below is between these frames, and the verifier uses the same labels.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05,x={(1cm,0cm)},y={(0.5cm,0.866cm)}]
  \fill[softrust] (0,0)--(3,1)--(0,1)--cycle;
  \fill[softrust] (3,1)--(-1,4)--(2,1)--cycle;
  \fill[softrust] (-1,4)--(0,0)--(0,3)--cycle;
  \fill[softblue] (0,1)--(2,1)--(0,3)--cycle;
  \begin{scope}
    \clip (0,0)--(3,1)--(-1,4)--cycle;
    \foreach \k in {-6,...,8} {
      \draw[gray!45,very thin] (\k,-2)--(\k,6);
      \draw[gray!45,very thin] (-6,\k)--(8,\k);
      \draw[gray!45,very thin] (\k+4,-4)--(\k-6,6);
    }
  \end{scope}
  \draw[inkblue,thick] (0,0)--(3,1)--(-1,4)--cycle;
  \draw[rust,thick] (0,1)--(3,1) (2,1)--(-1,4) (0,3)--(0,0);
  \foreach \p/\n/\a in {(0,0)/A/below left,(3,1)/B/right,(-1,4)/C/above,(0,1)/A'/left,(2,1)/B'/below right,(0,3)/C'/left}
    { \fill \p circle (1.6pt); \node[\a,font=\small] at \p {$\n$}; }
\end{tikzpicture}
\caption{One icosahedral face for $(i,j)=(1,3)$, with $E=(3,1)$, cut into the central piece $A'B'C'$ (blue) and three
corner triangles (orange). Each corner triangle joins its half-turn image in the neighbouring face to make a strip.}
\label{fig:pieces}
\end{figure}

\paragraph{Triangles as integer triples.} For a point in the interior of a small triangle take the floors of $X$,
$Y$ and $-X-Y$. This gives the same triple for every interior point, and the triples that occur are exactly
\[
T_r(x,y)=(x,\ y,\ -x-y-r),\qquad x,y\in\mathbb Z,\ r\in\{1,2\},
\]
since each unit lattice parallelogram is split by the line of integral $X+Y$ into one triangle of each kind. In a
piece's own frame, a triple $(l,m,m')$ lies in a central piece when $l\ge0$, $m\ge i$, $m'\ge-j$, and in a strip
when $0\le l<j$, $0\le m<i$. Crossing a side changes one entry of the triple by $2r-3=\pm1$ and fixes the other
two, because each side lies on one lattice line and the sum of the entries alternates between $-1$ and $-2$.

\paragraph{Planar distance.} The following is standard for the triangular lattice; we include it for completeness. For triples $u,v$ let $\delta=v-u$, $s=\delta_1+\delta_2+\delta_3$ and
$P(u,v)=|\delta_1|+|\delta_2|+|\delta_3|$. Each step changes $P$ by exactly one, and from any $v\ne u$ some step
decreases it: if $s\ge0$ some entry of $\delta$ is positive and, when $v$ has sum $-1$, that entry can be decreased;
if $v$ has sum $-2$ then $s\le0$ and a negative entry can be increased. So $P$ is the distance between triangles in
the planar triangular dual. Since $|s|\le1$, a short case check gives
\begin{equation}\label{eq:P}
P(u,v)=\max_{1\le k\le3}\ \max(2\delta_k-s,\ s-2\delta_k),
\end{equation}
a maximum of six linear forms. This is what makes the later conditions linear.

\section{Distances from a finite list of unfoldings}\label{sec:cert}

\begin{lemma}\label{lem:cert}
(A standard way to certify a breadth-first search.) Let $\Gamma$ be a connected graph, $u$ a vertex and $f\colon V(\Gamma)\to\mathbb Z$ a function with
(i) $f(u)=0$ and $f(x)>0$ for $x\ne u$; (ii) $|f(x)-f(y)|\le1$ for every edge $xy$; (iii) every $x\ne u$ has a
neighbour $y$ with $f(y)\le f(x)-1$. Then $f(x)$ is the distance from $u$ to $x$ for every $x$.
\end{lemma}

\begin{proof}
By (i) and (ii), along any path from $u$ the value of $f$ grows by at most one per step, so $f(x)\le d(u,x)$. From
$x\ne u$, condition (iii) gives a neighbour with smaller value; repeating gives a walk on which $f$ strictly
decreases, and by (i) it can stop only at $u$. Its length is at most $f(x)$, so $d(u,x)\le f(x)$.
\end{proof}

By symmetry we may put the source $u$ in one of two pieces: the central piece $C_0$ of the face $(0,1,2)$, or the
strip $S$ of the edge $\{0,1\}$. Indeed, the rotation group of the icosahedron acts transitively on oriented faces
with a chosen first corner, and hence on directed edges, and it maps pieces to pieces, so every central piece is an
image of $C_0$ and every strip an image of $S$. The source is then any triangle of $C_0$ or of $S$, with $i,j$ free.

For a source piece $s$ and each of the 50 target pieces $p$, the certificate supplies a finite list $M[s][p]$ of
\emph{images}: plane isometries $g(v)=aE+b\,RE+R^kv$ with integers $a,b$ and $k\in\{0,\dots,5\}$, written in the frame
of $p$. They are meant to be the developments of $p$ next to the source along the routes a shortest path might
take, but nothing in the proof relies on that (Figure~\ref{fig:images}). For a target triangle $v$ in $p$ set
\[
F(v)=\min_{g\in M[s][p]}P(u,g v).
\]
On triples, $R$ acts by $(l,m,m')\mapsto(-m-1,-m'-1,-l-1)$, and $aE+bRE$ adds $(X,Y,-X-Y)$ with $X=aj-bi$,
$Y=bj+(a+b)i$, so $F$ is a minimum of finitely many expressions of the form~\eqref{eq:P} with entries linear in
$i,j$ and the coordinates. The list for $p=s$ is the identity alone. In all there are $143$ images for a strip
source and $118$ for a central source.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95]
  \foreach \k in {0,1,2,3,4} {
    \fill[softblue] (0,0)--({60*\k}:3)--({60*\k+60}:3)--cycle;
    \draw[inkblue] (0,0)--({60*\k}:3)--({60*\k+60}:3)--cycle;
  }
  \fill[softrust] (0,0)--(300:3)--(360:3)--cycle;
  \draw[rust,dashed] (0,0)--(300:3)--(360:3);
  \fill (0,0) circle (1.8pt);
  \draw[<-,shorten <=2pt] (0,0)--(-0.35,-0.75) node[below,font=\small] {pentagon};
  \coordinate (u) at (35:1.9);
  \coordinate (v) at (268:2.0);
  \coordinate (w) at (328:2.0);
  \fill (u) circle (1.8pt) node[above right,font=\small] {$u$};
  \fill (v) circle (1.8pt) node[below,font=\small] {$v$};
  \fill (w) circle (1.8pt) node[right,font=\small] {$gv$};
  \draw[thick,dotted] plot[smooth] coordinates {(u) (95:1.9) (150:1.95) (205:1.95) (v)};
  \draw[thick] (u)--(w);
\end{tikzpicture}
\caption{Why several developments are needed. The five faces at a pentagon fill only $300^\circ$ of the plane. A
target $v$ in the fifth face can be reached from $u$ the long way round, through the other faces, or across the
gap, where the fifth face is developed a second time (orange) and $v$ appears as $gv$. Each development gives a
planar distance from $u$, and $F$ takes the smallest. The proof never asks which development is right: the local
tests of Proposition~\ref{prop:cert} certify the minimum.}
\label{fig:images}
\end{figure}

The certificate is accepted if two tests pass.

\textbf{Zero.} For $p\ne s$ no image of a target triangle of $p$ is the source triangle: $P(u,gv)\ge1$ for all $v$ in
$p$ and all $g\in M[s][p]$.

\textbf{Gluing.} For every step of the surface from a triangle $v$ of $p$ to a triangle $b$ of another piece $q$,
let $h$ be the chart change across that seam, from the frame of $q$ to the frame of $p$. Then
$F(b)\le P(u,mhb)$ for every $m\in M[s][p]$.

\begin{proposition}\label{prop:cert}
If Zero and Gluing hold for all $i,j$ and all triangles, then $F$ is the graph distance from $u$ in $G_{i,j}$.
\end{proposition}

\begin{proof}
We check the conditions of Lemma~\ref{lem:cert}. $F(u)=P(u,u)=0$, and $F>0$ elsewhere: in the source piece because
$P$ is positive off $u$, in other pieces by Zero. For (ii), take an edge from $v$ in $p$ and choose $m$ with
$F(v)=P(u,mv)$. If the neighbour $v'$ is in $p$, then $F(v')\le P(u,mv')\le P(u,mv)+1$, since $mv$ and $mv'$ are
planar neighbours. If it is $b$ in $q$, Gluing gives $F(b)\le P(u,mhb)\le F(v)+1$, since $mhb$ is again a planar
neighbour of $mv$. Applying this from both ends of the edge gives $|F(v)-F(v')|\le1$. For (iii), one of the three
planar neighbours of $mv$ is one step closer to $u$. It is the image under $m$ (or $mh$) of the surface neighbour
across the same side of $v$, and the same two estimates bound its value by $F(v)-1$.
\end{proof}

A wrong guess for the lists cannot produce a wrong answer: whatever the lists are, if they pass Zero and Gluing then
$F$ is the distance, by the proposition.

\paragraph{Which seams.} When $i>0$, every seam of positive length lies inside one icosahedral face and separates two
of its four pieces (the central piece and the three strips through its edges), because each open icosahedral edge
lies inside its strip. A step crosses a whole side, so pieces meeting only at a point need no test. Each of the
$20$ faces has $12$ ordered pairs of distinct pieces, giving $240$ chart changes; when $i=0$ the seams are the
icosahedral edges between adjacent central pieces, $60$ ordered pairs. Lemma~\ref{lem:cert} needs no special
treatment at the pentagons: they are vertices of the dual like any other.

\section{Reduction to linear systems}\label{sec:linear}

Each test is a statement ``for all integers $i,j$ in a range and all triangles $u$, $v$ (or $u$, $b$) satisfying the
membership inequalities, an inequality between minima and maxima of linear forms holds''. Its negation asks for an
integer solution of a system of linear inequalities, some of them disjunctions. For Zero, the system says that
$P(u,gv)\le0$, which is six linear inequalities. For Gluing with a continuation $m'=mh$ that is not already in
$M[s][q]$, it says that for some integer $t$
\[
P(u,m'b)\le t\qquad\text{and}\qquad P(u,nb)\ge t+1\ \text{ for every } n\in M[s][q],
\]
where each ``$P\ge t+1$'' is the disjunction of its six linear forms being at least $t+1$. If $m'$ is in
$M[s][q]$ the inequality holds by the definition of $F$. The variables are $i,j$, the coordinates $x,y$ and $z,w$ of the two triangles
(their kinds $r$ are fixed by enumerating the four cases), and $t$.

The program refutes each system by a finite tree of the following steps, all in exact integer arithmetic.

\begin{enumerate}
\item A row $a\cdot\mathbf v+c\le0$ with $a=0$ and $c>0$ is a contradiction. A row with $a\ne0$ is replaced by
$(a/g)\cdot\mathbf v+\lceil c/g\rceil\le0$, where $g$ is the gcd of the entries of $a$; this has the same integer
solutions.
\item Fourier--Motzkin elimination of one variable: keep the rows without it, and for each pair of rows with
opposite signs in that variable add the positive combination that cancels it. Every integer (indeed real) solution
of the old system satisfies the new one, so a contradiction in the new system refutes the old.
\item Branching: replace a system by two systems, $v\le k$ and $v\ge k+1$ for an integer $k$; or replace a
disjunction by one system for each of its alternatives. The cases are exhaustive.
\end{enumerate}

A test point is used only to choose where to branch; its correctness plays no part in soundness. A system counts as
refuted only when every leaf of its tree ends in a contradiction of step~1, and an unresolved leaf stops the program
with an error. No floating point, linear-programming solver or search is trusted.

\section{The two bounds}\label{sec:bounds}

By Proposition~\ref{prop:cert}, $\diam(G_{i,j})$ is the largest value of $F$ over all sources $u$ in $C_0\cup S$ and
all targets.

\paragraph{Upper bound.} Split the range into the diagonal, the outer region $j\ge3i$, and four middle regions:
$j\le2i-2$, $j=2i-1$, $j=2i$ and $j\ge2i+1$ (all with $i<j<3i$). In each region the claimed value is
$\max(B,\lfloor N/3\rfloor)$ with $B$ linear, or just $B$ on the diagonal and outer region:
\begin{center}\small
\begin{tabular}{lll}
\toprule
region & $B$ & $N$\\
\midrule
$j=i$ & $L-1$ & none\\
$j\ge3i$ & $H-1$ & none\\
$i<j\le2i-2$ & $L$ & $8i+18j+1$\\
$j=2i-1$ & $L$ & $8i+18j$\\
$j=2i$ & $L$ & $16i+14j-2$\\
$2i+1\le j<3i$ & $H$ & $16i+14j-1$\\
\bottomrule
\end{tabular}
\end{center}
This is Theorem~\ref{thm:main} rewritten: in each middle region the two arguments of the minimum in $N$ compare the
same way, and $L$ or $H$ is the larger linear term ($L-H=4i-2j$). For each source type, each of the 50 target
pieces, each of the four pairs of triangle kinds and each region, the program refutes the system
\[
t\ge B+1,\qquad 3t\ge N+1\ \ (\text{when } N \text{ is present}),\qquad P(u,mv)\ge t\ \ \text{for all } m\in M[s][p],
\]
which is exactly a target at distance more than the claim.

\paragraph{Lower bound.} Write $(p,r,x,y)$ for the triangle $T_r(x,y)$ of piece $p$, and name four more pieces: the
central piece $Q$ of face $(11,9,8)$ and the strips $U=\{8,11\}$, $V=\{7,8\}$, $W=\{3,8\}$. The following pairs are
at distance at least the baseline value.
\begin{center}\small
\begin{tabular}{lll}
\toprule
range & source & target\\
\midrule
$i=0$ & $(C_0,1,0,0)$ & $(Q,1,0,0)$\\
$j=i$ & $(S,1,0,0)$ & $(U,2,j-1,i-1)$\\
$j\ge3i,\ i>0$ & $(S,2,j-1,i-1)$ & $(W,2,j-1,i-1)$\\
$i<j\le2i$ & $(C_0,1,0,i)$ & $(Q,1,j-i-1,i)$\\
$2i<j<3i$ & $(S,1,j-i,j-2i)$ & $(U,2,i-1,0)$\\
\bottomrule
\end{tabular}
\end{center}
When $d=\lfloor N/3\rfloor$ exceeds the baseline, put $t=\lfloor d/2\rfloor$ and $Z=2i+3j-t-1$; these pairs are at
distance at least $d$:
\begin{center}\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lll}
\toprule
case & source & target\\
\midrule
$d$ even & $(S,2,t-2i-2j,t-3i-2j+\max(2i-j-1,0))$ & $(V,2,j-1,0)$\\
$d$ odd, $j\ge2i$\hspace{-2pt} & $(S,1,j-i,i-1)$ & $(U,1,Z,Z-\max(j-2i,1))$\\
$d$ odd, $j<2i$ & $(S,1,j-1,[j\le2i-2])$ & $(V,2,t-2i-2j+1,t-i-3j-1)$\\
\bottomrule
\end{tabular}
\end{center}
For each row the program refutes two kinds of system: that a listed triangle violates a membership inequality, and
that some image $m$ has $P(u,mv)$ at most the claimed value minus one. The second table is used under the
constraints $d=2t+e$ with $e\in\{0,1\}$, $3d\le N\le3d+2$ and $d\ge B+1$, which describe exactly when it applies.
Since $F(v)$ is the distance, this gives $\diam\ge$ the claim, and with the upper bound, Theorem~\ref{thm:main}.

On a laptop the whole verification takes about ten seconds. It makes $1036$ calls to the refutation procedure for
Zero, $10{,}708$ for Gluing, $24{,}742$ for the upper bound (with $5$ integer splits) and $245$ for the lower bound.

\section{Proof of Theorem~\ref{thm:bound}}

Write $T=i^2+ij+j^2$, $D=\diam(G_{i,j})$, $s=\sqrt{100T/3}=\sqrt{5n/3}$ and $A=5(i+j)$. Since $D$ is an integer,
the bound $D\ge\lfloor s\rfloor-1$ is equivalent to $s<D+2$. We have
\[
3(s^2-A^2)=100T-75(i+j)^2=25(j-i)^2 .
\]

\emph{Near the diagonal.} If $j=i$ then $s=A=10i$ and $D+2=10i+1>s$. If $j=i+1$ with $i\ge1$, then
$D\ge L=A-1$, so $D+2\ge A+1$, and $s^2=A^2+\tfrac{25}{3}<(A+1)^2$. The bound holds.

\emph{The middle, $i+2\le j<3i$} (so $i\ge2$). Put $k=j-2i$. Then
\[
N-3A=-i+\min(3k+1,\,-k-1)-[k\in\{-1,0\}]\le-i-2\le-4,
\]
because for $k<0$ the first argument is at most $-2$, for $k>0$ the second is, and at $k=0$ the indicator supplies
the missing unit. Hence $\lfloor N/3\rfloor+2\le A$. Also $L+2-A=i-j+2\le0$, and $H+2-A=j-3i+2\le0$ unless
$j=3i-1$. So $D+2\le A<s$ except at $j=3i-1$, where $D+2=A+1$ and
\[
3\bigl(s^2-(A+1)^2\bigr)=25(2i-1)^2-6A-3=100i^2-220i+52=100(i-2)^2+180(i-2)+12>0 .
\]
The bound fails throughout this range, which lies inside $2j<11i-6$ since $2j\le6i-2$.

\emph{The outer region, $j\ge3i$.} Here $D+2=2i+6j+1$, and expanding gives
\[
3\bigl((D+2)^2-s^2\bigr)=4(2j-11i+7)(j+2i+1)-25 .
\]
If $2j\le11i-7$ the first factor is at most zero and the expression is negative. Otherwise $2j-11i+7\ge1$; then
$j+2i+1\ge11$ when $i\ge2$, the factors are at least $2$ and $6$ when $i=1$ (as $j\ge3$), and at least $9$ and $2$
when $i=0$; in each case the product exceeds $25/4$. So in this region the bound holds exactly when $2j\ge11i-6$,
which completes the proof.

\section{Independent checks}\label{sec:checks}

The proof is the verifier of Sections~\ref{sec:cert}--\ref{sec:bounds}. Three further checks guard against an error
in encoding the surface, which the verifier cannot detect by itself.

\emph{Breadth-first search on a separate construction.} A second program builds $G_{i,j}$ directly from barycentric
coordinates on the icosahedron, shares no code with the verifier, and checks that the result has $10T+2$ lattice
points, exactly twelve of degree five, $20T$ triangles and a cubic dual. Breadth-first search from every triangle
touching one closed face (enough, by transitivity on faces) gives the diameter. It agrees with
Theorem~\ref{thm:main} on all $594$ graphs with $j\le33$, on the $22$ graphs $G_{i,34}$ with $i\le21$, and on $15$
graphs at $j=37,40,44$ placed on the region boundaries, with no mismatch.

\emph{Planted errors.} Sixteen deliberate errors were each rejected: in the stored-image verifier, claims one
too small on the diagonal and in the outer region, two wrong numerators, lower bounds one too large in two regions,
a wrong rotation action, a reversed face orientation and a wrong lattice translation; the deletion of three single
images; and in the second verifier, walks cut to six steps, a wrong claim, a wrong numerator and a wrong lower bound.

\emph{A second certificate.} As a cross-check, the image lists can be replaced by a uniform rule: all developments along walks of at
most seven steps between pieces, each step inside a face shared by the two pieces, consecutive steps in different
faces, and no four consecutive strips around one icosahedral vertex. A second verifier accepts this certificate
($11{,}659$ calls). It tests Zero and Gluing only on walks anchored at the source pieces, and the upper bound only
for $40$ combinations of source and target pieces; we have not written out the symmetry argument that these cases
cover all others, so Theorem~\ref{thm:main} rests on the first verifier alone. Seven steps are needed: in $G_{3,7}$,
for the source $T_1(5,0)$ in $S$ and the target $T_1(3,3)$ in the central piece of the face $(11,8,7)$, the
smallest planar distance over all developments along at most six steps is $48$, while the seven-step image
$(0,-3,1)$ gives the distance $47$; the verifier rejects the six-step rule.

\emph{Theorem~\ref{thm:bound}} was also checked numerically, with exact integer square roots, for every pair with
$j\le3000$.

\paragraph{Data and code.} The verifier, the image lists, the second certificate, the breadth-first search and the
numerical checks are in the folder \texttt{icosahedral-fullerene-diameters} of
\url{https://github.com/jvvk/mathematics} (tag \texttt{icosahedral-fullerene-diameters-v1}), archived as
\href{https://doi.org/10.5281/zenodo.25831522}{doi:10.5281/zenodo.25831522}.

\section*{Acknowledgement and use of AI}
The author used AI tools in this work. OpenAI's Codex (GPT-6.3-Astra) found the formula, the piece decomposition (which, we later found, is Gailiunas's \cite{Ga04}),
the image lists, the far pairs and the second certificate, wrote the verifier, and proved Theorem~\ref{thm:bound}.
Anthropic's Claude (Opus~5.5) built the independent construction and ran the breadth-first searches, read and
tested the verifier with planted errors, rechecked the proof of Theorem~\ref{thm:bound}, and drafted the text. The
author is responsible for the content.

\end{document}